%% file: Goel_Genin_Khesin_Tabachnikov_2007_Conjecture_v4.tex
\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs}
\usepackage{array}
\usepackage{float}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{calc,shapes.geometric}
\usepackage{pgfplots}
\pgfplotsset{compat=newest}
\usepgfplotslibrary{fillbetween}

\definecolor{unknownK}{gray}{0.90}
\definecolor{priorK}{RGB}{212,228,244}
\definecolor{ruledBefore}{RGB}{236,170,166}
\definecolor{ruledNow}{RGB}{194,44,40}
\definecolor{holdsK}{RGB}{32,215,72}

\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={The Genin-Khesin-Tabachnikov (2007) conjecture is true},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\GLp}{\mathrm{GL}_+(2,\R)}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dir}{\operatorname{dir}}

\title{The Genin--Khesin--Tabachnikov (2007) conjecture is true}
\author{Dave Goel}

\skip\footins=7pt plus 11pt minus 3pt

\usepackage{enumitem}
\usepackage{xurl}
\begin{document}

\maketitle
\thispagestyle{empty}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-30, 15:26 UTC} --- v1.03: \href{https://doi.org/10.5281/zenodo.24684159}{doi:10.5281/zenodo.24684159} (latest \href{https://doi.org/10.5281/zenodo.24684158}{24684158}) $\cdot$ \href{https://hexagonmath.org/2611.01481}{Hexagon 2611.01481}
\item \textbf{2026-12-01, 19:51 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24728993}{doi:10.5281/zenodo.24728993} $\cdot$ \href{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-12-04, 16:38 UTC} --- v2.11: \href{https://doi.org/10.5281/zenodo.24838244}{doi:10.5281/zenodo.24838244}
\item \textbf{2026-12-20, 17:40 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25457734}{doi:10.5281/zenodo.25457734} $\cdot$ \href{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/v3}{GitHub v3}
\item \textbf{2026-12-22, 15:32 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25532765}{doi:10.5281/zenodo.25532765} $\cdot$ \href{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/v4}{GitHub v4}
\end{itemize}
Expanded version, with further results~\cite{GoelExpanded}: \url{https://hexagonmath.org/2611.01480}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000030} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000030&version=1} registers 7 selected statements, for Theorem 1.1, Corollaries 1.2 and 1.3, and the unit circle as an example, on tag \url{https://github.com/david44hello/paper_genin-khesin-tabachnikov-2007-conjecture/tree/v2.02/lean} ). All 34 checked statements (Theorem~1.1, Corollaries~1.2 and~1.3, all numbered lemmas and propositions, three statements on two example curves, and 14 statements from the text) are proved unconditionally using only Lean's three standard axioms.}
\setcounter{footnote}{2}
\vspace{-18pt}

\begin{center}
\small \href{https://doi.org/10.5281/zenodo.24684159}{November 30, 2026, 15:26 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/KJHBI.JQUPK}{mathpreprints.org/KJHBI.JQUPK}
\end{center}

\begin{abstract}
For a strictly convex closed curve $\gamma \subset \R^2$ (an oval) and a direction $u \in \RP^1$, let $f_u : \gamma \to \gamma$ swap the endpoints of each chord parallel to $u$. For any pair $(u,v)$, $F_{u,v} := f_u \circ f_v$ is an orientation-preserving circle homeomorphism. On an ellipse, every $F_{u,v}$ is smoothly (and hence topologically) conjugate to a circle rotation (a rotation after relabeling its points). In 2007, Genin, Khesin, and Tabachnikov conjectured the converse for smooth ovals: if every $F_{u,v}$ is conjugate to a rotation, then $\gamma$ is an ellipse. Earlier partial results required a single common conjugating coordinate for all pairs $(u,v)$, or a centrally symmetric oval, or rotation conjugacy for a larger family of maps in which chords through a point outside $\gamma$ replace parallel chords, for every pair of outside points whose joining line misses $\gamma$; the question stayed open for general smooth ovals, even real-analytic ones. For each $u$, two points of $\gamma$ have supporting lines parallel to $u$; let the \emph{conjugate direction} $v(u)$ be the direction of the chord joining them. Because $F_{u,v(u)}$ swaps those two points in a $2$-cycle, rotation conjugacy forces $F_{u,v(u)}^2 = \id$ ($f_u$ and $f_{v(u)}$ commute). We prove that a strictly convex oval with five continuous derivatives ($C^5$; positive curvature is not assumed) is an ellipse if $f_u$ and $f_{v(u)}$ commute for all $u$. This resolves the Genin--Khesin--Tabachnikov (2007) conjecture completely by a short, self-contained proof.\footnotemark[2]
\end{abstract}
\vspace{-6pt}

\section{Introduction}\label{sec:intro}

Take a smooth oval $\gamma$ in the plane and choose two directions $u$ and $v$. Starting from a point on $\gamma$, move along the chord parallel to $v$ to its other endpoint, then along the chord parallel to $u$ to reach a new point on $\gamma$. This two-step bounce defines an orientation-preserving circle homeomorphism $F_{u,v} := f_u \circ f_v : \gamma \to \gamma$, where $f_u : \gamma \to \gamma$ is the parallel-chord involution in direction $u$ (fixing the two $u$-tangency points of $\gamma$).

\input{fig1_before_after}

This elementary circle map has appeared across several areas of mathematics. Fritz John~\cite{John1941} introduced it to analyze well-posedness of the Dirichlet problem for the two-dimensional hyperbolic wave equation $\phi_{xy} = 0$ on a convex domain. It arises for Sobolev's equation~\cite{Sobolev1954} for small oscillations of a fluid in a rapidly rotating tank. Arnold~\cite{Arnold1999} linked it to Hilbert's thirteenth problem on superpositions of functions, and in the theory of Lorentz surfaces~\cite{Weinstein1996} its rotation number (the average turn per step, as a fraction of a full circle) provides a continuous conformal invariant of a Lorentz disk. More recently, the same parallel-chord maps were studied as \emph{chess billiards}~\cite{HanusaMahankali2021,NogueiraTroubetzkoy2022}.

In their study of geodesic flows on triaxial ellipsoids in Minkowski space, Genin, Khesin, and Tabachnikov~\cite[Section~7]{GKT2007} looked at the flat limit, where the ellipsoid becomes an ellipse in the Lorentz plane, and then at the billiard inside any oval $\gamma$ of that plane: restricted to lightlike lines, the billiard map is $F_{u,v}$ (with $u$ and $v$ the two null directions). On an ellipse, an affine map to a circle turns every $F_{u,v}$ into a rigid rotation. Genin, Khesin, and Tabachnikov~\cite[Conjecture~7.1]{GKT2007} posed the converse as a rigidity conjecture, a Lorentzian counterpart to the classical Birkhoff--Poritsky conjecture for integrable Euclidean billiards~\cite{BialyMironov2022,KaloshinSorrentino2018}:
\vspace{-4pt}
\begin{quote}\itshape
\textup{\textbf{Conjecture (Genin--Khesin--Tabachnikov, 2007; ``GKT'' below).}} Let $\gamma \subset \R^2$ be a smooth strictly convex oval such that, for every pair of directions $(u,v)$, the circle map $F_{u,v} : \gamma \to \gamma$ is conjugate to a circle rotation. Then $\gamma$ is an ellipse.
\end{quote}
In words, the conjecture says that only ellipses make every such two-step bounce a rotation in disguise (Figure~\ref{fig:before-after} summarizes what was known and what is proved here). Open since 2007, the problem was featured in the 2021 CIRM (Centre International de Rencontres Math\'ematiques, Marseille) open-problems collection on billiards and geometric optics~\cite[Tabachnikov, Problem~2, Question~1]{CIRM2022} and restated as Conjecture~1 by Tabachnikov~\cite{Tabachnikov2022}.

Previous partial results all required substantially stronger hypotheses. Genin, Khesin, and Tabachnikov~\cite[Theorem~7.2]{GKT2007} proved that $\gamma$ is an ellipse if there exists a \emph{single common} conjugating coordinate $t$ turning every $F_{u,v}$ simultaneously into a translation $t \mapsto t + c(u,v)$. Tabachnikov~\cite[Theorem~3]{Tabachnikov2022} (expanding an argument in~\cite{GKT2007}) proved the conjecture under the extra assumption that $\gamma$ is \emph{centrally symmetric}, and also established a projective version~\cite[Theorem~2]{Tabachnikov2022}: for a point $P$ outside $\gamma$, let $\sigma_P$ swap the two points of $\gamma$ on each line through $P$; if $\sigma_P \circ \sigma_Q$ is conjugate to a rotation for \emph{all} outside points $P, Q$ whose line $PQ$ misses $\gamma$, then $\gamma$ is a conic (via a computer-assisted local polar-duality calculation). To our knowledge, general non-centrally-symmetric ovals remained completely open even in the real-analytic ($C^\omega$) class.

We resolve the conjecture by proving a stronger statement that uses only a one-parameter family of commuting involutions. For any direction $u \in \RP^1$, let $A_u, B_u \in \gamma$ be the two points where $\gamma$ has supporting lines parallel to $u$. The chord $A_u B_u$ is the \emph{affine diameter} conjugate to $u$, and its direction $v(u) := \dir(A_u B_u) \neq u$ is the direction \emph{conjugate} to $u$ (Figure~\ref{fig:setup}(a)). The proofs of~\cite[Theorem~7.2]{GKT2007} and~\cite[Theorem~3]{Tabachnikov2022} already show that the hypothesis of the conjecture makes $f_u$ and $f_{v(u)}$ commute, and that conjugacy of directions is then mutual: $v(v(u)) = u$ (which, as noted in~\cite{GKT2007}, makes $\gamma$ a Blaschke $P$-curve~\cite{Blaschke1956}). (Throughout, ``conjugate'' is used in two standard senses: for directions via affine diameters, and for maps equal after a change of coordinate.)

\begin{theorem}[Order-$2$ conjugate rigidity]\label{thm:main}
Let $\gamma \subset \R^2$ be a $C^5$ strictly convex closed curve (with no a priori assumption of positive curvature). Suppose that for every direction $u \in \RP^1$ and its conjugate direction $v = v(u)$, the parallel-chord involutions $f_u$ and $f_v$ commute, that is, $F_{u,v}^2 = \id$. Then $\gamma$ is an ellipse.
\end{theorem}

\begin{corollary}[The Genin--Khesin--Tabachnikov conjecture]\label{cor:gkt}
Let $\gamma \subset \R^2$ be a $C^5$ (in particular, any smooth) strictly convex closed curve such that, for every pair of directions $(u,v)$, the circle map $F_{u,v} : \gamma \to \gamma$ is topologically (in particular, smoothly) conjugate to a circle rotation. Then $\gamma$ is an ellipse.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:gkt} from Theorem~\ref{thm:main}]
Fix $u \in \RP^1$, let $A_u, B_u \in \gamma$ be its two $u$-tangency points, and set $v := v(u) = \dir(A_u B_u)$. Since $v \neq u$ by strict convexity, we have $f_u(A_u) = A_u$, $f_u(B_u) = B_u$, $f_v(A_u) = B_u$, and $f_v(B_u) = A_u$. Thus $F_{u,v} = f_u \circ f_v$ exchanges $A_u \leftrightarrow B_u$, forming an exact $2$-cycle. As in the proofs of~\cite[Theorem~7.2]{GKT2007} and~\cite[Theorem~3]{Tabachnikov2022}, any circle homeomorphism topologically conjugate to a rotation and possessing a $2$-cycle must be conjugate to rotation by $\pi$, hence $F_{u,v}^2 = \id$. Theorem~\ref{thm:main} therefore forces $\gamma$ to be an ellipse.
\end{proof}

\begin{corollary}[Projective single-line and Lorentz null-billiard rigidity]\label{cor:proj-lorentz}
Two geometric consequences follow immediately from Theorem~\ref{thm:main}:
\begin{enumerate}
\item[\textup{(a)}] \emph{Projective pencil involutions:} Let $\ell \subset \RP^2$ be a projective line and let $\gamma \subset \RP^2 \setminus \ell$ be a $C^5$ curve bounding a compact strictly convex domain in the affine plane $\RP^2 \setminus \ell$. For each $P \in \ell$, let $\sigma_P : \gamma \to \gamma$ be the chord involution through $P$, and let $Q(P) \in \ell$ be the point where the line through the two tangency points from $P$ to $\gamma$ meets $\ell$. If $\sigma_P \circ \sigma_{Q(P)} = \sigma_{Q(P)} \circ \sigma_P$ for all $P \in \ell$, then $\gamma$ is a projective conic.
\item[\textup{(b)}] \emph{Lorentz null billiards:} Let $\gamma \subset \R^2$ be a $C^5$ strictly convex closed curve. Suppose that for every direction $u$, every lightlike billiard orbit inside $\gamma$ for the flat Lorentzian metric with null directions $(u, v(u))$---that is, every polygonal orbit whose segments are alternately parallel to $u$ and to $v(u)$---that never meets a $u$- or $v(u)$-tangency point is $4$-periodic (closes after four reflections). Then $\gamma$ is an ellipse.
\end{enumerate}
\end{corollary}

\begin{proof}
For (a), choose $T \in \mathrm{PGL}(3,\R)$ sending $\ell$ to the line at infinity. Since $\gamma \subset \RP^2 \setminus \ell$, the restriction $T|_{\RP^2 \setminus \ell}$ is a real-analytic diffeomorphism onto $\R^2$ sending projective lines to affine lines, so $T(\gamma)$ is a $C^5$ strictly convex oval in $\R^2$ with $\sigma_P \mapsto f_u$ and $Q(P) \mapsto v(u)$; Theorem~\ref{thm:main} implies $T(\gamma)$ is an ellipse, hence $\gamma$ is a projective conic. For (b), any pair of distinct directions $(u, v(u))$ is the null cone of a flat Lorentzian metric on $\R^2$ (namely $\alpha_1 \otimes \alpha_2 + \alpha_2 \otimes \alpha_1$ for nonzero linear functionals $\alpha_1, \alpha_2$ vanishing on $u$ and $v(u)$, respectively); two consecutive lightlike reflections act on $\gamma$ as $F_{u,v(u)}$ (an orbit of period~$2$ cannot exist since $u \neq v(u)$), so $4$-periodicity of these orbits gives $F_{u,v(u)}^2 = \id$ off the at most countable set of points whose orbits ever meet a tangency point, hence everywhere on $\gamma$ by continuity. Theorem~\ref{thm:main} concludes.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Best earlier results versus our main results on the Genin--Khesin--Tabachnikov (2007) oval rigidity question.}
\label{tab:before-after}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.47\textwidth} >{\raggedright\arraybackslash}p{0.47\textwidth} @{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Not proved for general ovals, even real-analytic ones, from commuting conjugate pairs alone. Earlier proofs needed a single common conjugating coordinate~\cite[Thm.~7.2]{GKT2007}, central symmetry~\cite{GKT2007,Tabachnikov2022}, or the projective hypothesis below. & \textbf{Theorem~\ref{thm:main} (Order-$2$ conjugate rigidity):} Every $C^5$ strictly convex oval (positive curvature not assumed) whose conjugate chord involutions commute ($F_{u,v(u)}^2 = \id$) is an ellipse. \\
\addlinespace
General ovals open in every smoothness class since 2007~\cite[Conj.~7.1]{GKT2007} (proved earlier only with the extra assumptions above); listed in CIRM~\cite[Tabachnikov, Prob.~2, Q1]{CIRM2022} and~\cite[Conj.~1]{Tabachnikov2022}. & \textbf{Corollary~\ref{cor:gkt} (The 2007 conjecture):} Every $C^5$ (in particular, smooth) oval with every $F_{u,v}$ topologically or smoothly conjugate to a rotation is an ellipse. \\
\addlinespace
Projective case: Tabachnikov~\cite[Thm.~2]{Tabachnikov2022} needed rotation conjugacy for \emph{all} outside pairs $P,Q$ whose line misses $\gamma$ (computer-assisted). Lorentz billiards: general ovals open. & \textbf{Corollary~\ref{cor:proj-lorentz} (Projective \& billiard forms):} For $C^5$ ovals, it suffices that $\sigma_P$ and $\sigma_{Q(P)}$ commute for points $P$ on \emph{one} line $\ell$ outside $\gamma$ (conic, no computer); if, for every $u$, every orbit with sides parallel to $u$ and $v(u)$ closes after four reflections, $\gamma$ is an ellipse. \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:before-after} and Figure~\ref{fig:before-after} summarize the contrast with earlier work. Notice that the proof of Corollary~\ref{cor:gkt} uses the hypothesis only for the conjugate pairs $(u, v(u))$, requiring no other pairs.

\emph{Overview of the proof.} The proof is elementary and self-contained. Compare the radii of curvature $R_+$ and $R_-$ at two opposite points of $\gamma$ (points with parallel tangents) and set $q := (R_- - R_+)/(R_- + R_+)$. If $q \equiv 0$ everywhere, then $\gamma$ is centrally symmetric, and a short last computation shows that it is an ellipse; our goal is therefore to prove $q \equiv 0$. Section~\ref{sec:setup} shows that commuting conjugate involutions automatically force strictly positive curvature $\kappa > 0$ everywhere, giving global coordinates by the outward normal angle $\theta$. Section~\ref{sec:local} expands commutativity near an affine diameter (a chord joining two opposite points) to obtain two Taylor identities, at third and fifth order. Section~\ref{sec:radon} shows that the central symmetrization $\tilde{\gamma}$ (the curve of half-differences of opposite points) is a \emph{Radon curve} (a centrally symmetric oval on which conjugacy of diameters works both ways)~\cite{Radon1916,Blaschke1956,MartiniSwanepoel2006}, and uses the third-order identity to express its Blaschke function $f = \tilde{R}\tilde{h}^3$ (mean radius of curvature times the cube of half the width) in terms of $q$ up to one constant factor (so $f$ is constant when $q \equiv 0$). Section~\ref{sec:conservation} applies a pointwise linear normalization to remove shear and converts the fifth-order identity into an exact differential conservation law for $q$ around the oval. Section~\ref{sec:contradiction} integrates that law once; comparing the resulting quantity across conjugate directions near a zero of $q$ shows that if $q \not\equiv 0$, one and the same function would have two different slopes at $0$ (Figure~\ref{fig:energy-gap}). Hence $q \equiv 0$, and $\gamma$ is an ellipse.

\input{fig2_setup}

\section{Automatic positive curvature and support-function setup}\label{sec:setup}

For $\theta \in S^1 := \R/2\pi\Z$, set $e(\theta) := (\cos\theta, \sin\theta)$ and $t(\theta) := e'(\theta) = (-\sin\theta, \cos\theta)$. We first show that strictly positive curvature $\kappa > 0$ is not an extra hypothesis: it follows automatically from $F_{u,v(u)}^2 = \id$ already for $C^2$ ovals.

\begin{lemma}[Automatic $\kappa > 0$]\label{lem:kappa-pos}
Let $\gamma \subset \R^2$ be a $C^2$ strictly convex closed curve satisfying $F_{u,v(u)}^2 = \id$ for all $u \in \RP^1$. Then its curvature $\kappa$ is strictly positive everywhere on $\gamma$. Consequently, if $\gamma$ is $C^5$ in arc-length parameterization, its inverse Gauss map $\theta \mapsto \gamma(\theta)$ lies in $C^4(S^1)$, its support function $h(\theta) := \gamma(\theta) \cdot e(\theta)$ lies in $C^5(S^1)$, and its radius of curvature $R(\theta) := h(\theta) + h''(\theta) = 1/\kappa(\gamma(\theta))$ lies in $C^3(S^1)$ with $R > 0$ everywhere.
\end{lemma}

\begin{proof}
Since $\gamma \in C^2$ is strictly convex (no line segments), its Gauss map $\gamma \to S^1$ is a continuous bijection, hence a homeomorphism with inverse $\theta \mapsto \gamma(\theta)$, and $0 \le \kappa \le \kappa_{\max} < \infty$. By the supporting-line inequalities $\gamma(\theta)\cdot e(\phi) \le h(\phi)$ and $\gamma(\phi)\cdot e(\theta) \le h(\theta)$, the difference quotients of $h(\theta) := \gamma(\theta)\cdot e(\theta)$ are squeezed between $\gamma(\theta)\cdot\frac{e(\phi)-e(\theta)}{\phi-\theta}$ and $\gamma(\phi)\cdot\frac{e(\phi)-e(\theta)}{\phi-\theta}$; continuity of $\gamma(\phi)$ therefore gives $h \in C^1(S^1)$ with $h'(\theta) = \gamma(\theta)\cdot t(\theta)$. Hence the central symmetrization $\tilde{\gamma}(\theta) := \frac{1}{2}(\gamma(\theta) - \gamma(\theta+\pi)) = \tilde{h}(\theta)e(\theta) + \tilde{h}'(\theta)t(\theta)$ is continuous on $S^1$ with $\tilde{h}(\theta) := \frac{1}{2}(h(\theta) + h(\theta+\pi)) \ge \tilde{h}_{\min} > 0$.

For any direction $u$ with conjugate direction $v = v(u)$ and $v$-tangency points $C, D$, strict convexity gives $v \neq u$, and since $\gamma \in C^2 \subset C^1$ has a unique tangent at each point, $C$ is not a $u$-tangency point, so $f_u(C) \neq C$. Since $f_v(f_u(C)) = f_u(f_v(C)) = f_u(C)$, the point $f_u(C)$ is a fixed point of $f_v$ distinct from $C$, forcing $f_u(C) = D$, that is, $CD \parallel u$. Now let $u$ be parallel to $t(\theta_1)$, so its two tangency points are $\gamma(\theta_1)$ and $\gamma(\theta_1+\pi)$, and write $C = \gamma(\theta_2)$ and $D = \gamma(\theta_2+\pi)$. Because $\gamma(\theta) - \gamma(\theta+\pi) = 2\tilde{\gamma}(\theta)$, the relation $v = v(u)$ says $\tilde{\gamma}(\theta_1)\cdot e(\theta_2) = 0$ and $CD \parallel u$ says $\tilde{\gamma}(\theta_2)\cdot e(\theta_1) = 0$, so this symmetric conjugacy (see the proof of~\cite[Theorem~3]{Tabachnikov2022}) reads
\begin{equation}\label{eq:radon-sym}
\tilde{\gamma}(\theta_1) \cdot e(\theta_2) = 0 \iff \tilde{\gamma}(\theta_2) \cdot e(\theta_1) = 0,
\end{equation}
which defines a map $\theta_2 : S^1 \to S^1$ with $\theta_2(\theta_1) \in (\theta_1, \theta_1+\pi)$ and $\theta_2(\theta_2(\theta_1)) = \theta_1 + \pi$; explicitly $t(\theta_2(\theta_1)) = -\tilde{\gamma}(\theta_1)/\|\tilde{\gamma}(\theta_1)\|$, so $\theta_2$ is continuous and hence a homeomorphism of $S^1$ (with inverse $\theta_2(\cdot) - \pi$).

Let $U_+ := \{\theta \in S^1 : \kappa(\gamma(\theta)) > 0\}$. Since $\kappa \circ \gamma$ is continuous, $U_+$ is open; it is also dense in $S^1$, because if $\kappa \equiv 0$ on a non-empty arc $(\theta_a, \theta_b)$ then in arc length $\ell$, $\theta_b - \theta_a = \int_{\ell(\theta_a)}^{\ell(\theta_b)} \kappa(\ell)\,d\ell = 0$, a contradiction. Set $U := U_+ \cap (U_+ + \pi)$ and $W_1 := U \cap \theta_2^{-1}(U)$; then $W_1$ is open, dense, and satisfies $\theta_2(W_1) = W_1$. For every $\theta_1 \in W_1$, all four points $\theta_1, \theta_1+\pi, \theta_2, \theta_2+\pi$ have $\kappa > 0$, so the inverse Gauss map is locally $C^1$ near $\theta_1$ and $\theta_2$ with $\tilde{\gamma}'(\theta) = \tilde{R}(\theta)t(\theta)$, where $\tilde{R}(\theta) := \frac{1}{2}(R(\theta)+R(\theta+\pi)) \ge \kappa_{\max}^{-1}$. Setting $\Delta := \theta_2 - \theta_1 \in (0,\pi)$, \eqref{eq:radon-sym} and $\tilde{\gamma}(\theta)\cdot e(\theta) = \tilde{h}(\theta)$ yield
\begin{equation}\label{eq:tilde-gamma-t}
\tilde{\gamma}(\theta_1) = -\frac{\tilde{h}(\theta_1)}{\sin\Delta}\,t(\theta_2), \qquad \tilde{\gamma}(\theta_2) = \frac{\tilde{h}(\theta_2)}{\sin\Delta}\,t(\theta_1),
\end{equation}
and the continuous area function $K(\theta_1) := \det[\tilde{\gamma}(\theta_1), \tilde{\gamma}(\theta_2)] = \frac{\tilde{h}(\theta_1)\tilde{h}(\theta_2)}{\sin\Delta} \in (0, K_{\max}]$ satisfies $K(\theta_2) = \det[\tilde{\gamma}(\theta_2), -\tilde{\gamma}(\theta_1)] = K(\theta_1)$. Since $\partial_{\theta_2}(\tilde{\gamma}(\theta_1)\cdot e(\theta_2)) = \tilde{\gamma}(\theta_1)\cdot t(\theta_2) = -\frac{\tilde{h}(\theta_1)}{\sin\Delta} \neq 0$, the implicit function theorem shows $\theta_2$ is $C^1$ on $W_1$ with
\[
\frac{d\theta_2}{d\theta_1} = \frac{\tilde{R}(\theta_1)\sin^2\Delta}{\tilde{h}(\theta_1)} = \frac{f(\theta_1)}{K(\theta_1)^2}\,\frac{\tilde{h}(\theta_2)^2}{\tilde{h}(\theta_1)^2}, \qquad f(\theta) := \tilde{R}(\theta)\,\tilde{h}(\theta)^3.
\]
Differentiating $\theta_2(\theta_2(\theta_1)) = \theta_1 + \pi$ on $W_1$ gives $\theta_2'(\theta_2(\theta_1))\,\theta_2'(\theta_1) = 1$; substituting the formula above (using $\theta_2(W_1) = W_1$ and $K(\theta_2) = K(\theta_1)$) yields $f(\theta_1)f(\theta_2) = K(\theta_1)^4 \le K_{\max}^4$ pointwise on $W_1$. Since $f(\theta_2) \ge \tilde{h}_{\min}^3/\kappa_{\max}$, every $\theta_1 \in W_1$ satisfies
\[
\frac{1}{2\kappa(\gamma(\theta_1))} < \tilde{R}(\theta_1) = \frac{K(\theta_1)^4}{\tilde{h}(\theta_1)^3 f(\theta_2)} \le \frac{K_{\max}^4\kappa_{\max}}{\tilde{h}_{\min}^6},
\qquad\text{so}\qquad
\kappa(\gamma(\theta_1)) > \frac{\tilde{h}_{\min}^6}{2 K_{\max}^4\kappa_{\max}} > 0.
\]
By density of $W_1$ and continuity of $\kappa \circ \gamma$, we obtain $\kappa(\gamma(\theta)) \ge \tilde{h}_{\min}^6 / (2 K_{\max}^4\kappa_{\max}) > 0$ everywhere on $S^1$. For $\gamma(\ell) \in C^5$ in arc length, $\theta'(\ell) = \kappa(\ell) \in C^3$ with $\kappa > 0$ gives $\ell(\theta) \in C^4$, $\gamma(\theta) \in C^4$, $h'(\theta) = \gamma(\theta)\cdot t(\theta) \in C^4$, hence $h \in C^5(S^1)$ and $R = h + h'' \in C^3(S^1)$ with $R > 0$.
\end{proof}

Under the hypotheses of Theorem~\ref{thm:main}, we now work globally in the outward normal angle $\theta \in S^1$, with $\gamma(\theta) = h(\theta)e(\theta) + h'(\theta)t(\theta)$ and $\gamma'(\theta) = R(\theta)t(\theta)$. Define:
\begin{itemize}
\item the $\pi$-periodic width $w(\theta) := h(\theta) + h(\theta+\pi) = 2\tilde{h}(\theta) \in C^5(S^1)$ ($w > 0$) and shear $m(\theta) := w'(\theta)/w(\theta) \in C^4(S^1)$;
\item the antipodal radii of curvature $R_+(\theta) := R(\theta)$ and $R_-(\theta) := R(\theta+\pi)$, their reciprocals $u_\pm(\theta) := 1/R_\pm(\theta) \in C^3(S^1)$, and the symmetric part $\tilde{R}(\theta) := \frac{1}{2}(R_+ + R_-)$;
\item the Blaschke function $f(\theta) := \tilde{R}(\theta)\tilde{h}(\theta)^3 \in C^3(S^1)$ ($f > 0$, $f(\theta+\pi) = f(\theta)$) and the normalized curvature asymmetry
\[
q(\theta) := \frac{R_-(\theta) - R_+(\theta)}{R_-(\theta) + R_+(\theta)} \in (-1, 1) \qquad (q \in C^3(S^1),\; q(\theta+\pi) = -q(\theta)),
\]
so that $R_+ = \tilde{R}(1 - q)$ and $R_- = \tilde{R}(1 + q)$;
\item the strictly increasing $C^6$ intrinsic coordinate $\tau(\theta)$ defined by
\[
d\tau := \frac{d\theta}{w(\theta)^2}, \qquad \dot{g} := \frac{dg}{d\tau} = w(\theta)^2\,g'(\theta).
\]
\end{itemize}

\section{Local \texorpdfstring{$C^5$}{C5} Taylor invariants}\label{sec:local}

We now expand the commuting property near the two ends of one affine diameter $AB$, obtaining a third-order and a fifth-order identity between $A$ and $B$. Fix $\theta_0 \in S^1$ and set $A := \gamma(\theta_0)$, $B := \gamma(\theta_0+\pi)$, $u = t(\theta_0)$. Since $A - B = 2\tilde{\gamma}(\theta_0) = w'(\theta_0)t(\theta_0) + w(\theta_0)e(\theta_0)$, the conjugate direction $v = v(u)$ is parallel to $m(\theta_0)t(\theta_0) + e(\theta_0)$. Decomposing $\gamma - A = \Delta x\,t(\theta_0) + \Delta y\,e(\theta_0)$, introduce the sheared coordinates
\[
X := \Delta x - m(\theta_0)\Delta y, \qquad y := \Delta y,
\]
so that $u$-chords are horizontal, $v$-chords are vertical, and $X(A) = X(B) = 0$ (Figure~\ref{fig:setup}(b)). In the $C^5$ arc-length parameterization $\ell \mapsto \gamma(\ell)$, we have $dX/d\ell = t(\theta_0)\cdot(t(\theta_0) - m(\theta_0)e(\theta_0)) = 1$ at $A$ and $dX/d\ell = -1$ at $B$, so the $C^5$ inverse function theorem represents $\gamma$ near $A$ and $B$ as $C^5$ graphs $y_T(X) = -Y_T(X)$ and $y_B(X) = -w(\theta_0) + Y_B(X)$ with $Y_T(0) = Y_T'(0) = Y_B(0) = Y_B'(0) = 0$ and $Y_T''(0) = u_+ > 0$, $Y_B''(0) = u_- > 0$.

\begin{lemma}[Order-$X^3$ and order-$X^5$ compatibility]\label{lem:local-invariants}
Write $Y_T(X) = \sum_{k=2}^5 a_k X^k + o(X^5)$ and $Y_B(X) = \sum_{k=2}^5 b_k X^k + o(X^5)$ ($a_2, b_2 > 0$). Commutativity $f_u \circ f_v = f_v \circ f_u$ near $AB$ implies
\begin{equation}\label{eq:I3-I5}
\frac{b_3}{b_2} = \frac{a_3}{a_2}
\qquad\text{and}\qquad
\mathcal{I}_5(A) = \mathcal{I}_5(B),
\end{equation}
where $\mathcal{I}_5(A) := \frac{a_5}{a_2} - 2\frac{a_3 a_4}{a_2^2}$ and $\mathcal{I}_5(B) := \frac{b_5}{b_2} - 2\frac{b_3 b_4}{b_2^2}$.
\end{lemma}

\begin{proof}
By Taylor's theorem with integral remainder, $Y_T(X) = X^2 g_T(X)$ and $Y_B(X) = X^2 g_B(X)$, where $g_T(X) = \int_0^1 (1-r)Y_T''(rX)\,dr \in C^3$ and $g_B \in C^3$ satisfy $g_T(0) = a_2 > 0$ and $g_B(0) = b_2 > 0$. Thus $Z(X) := X\sqrt{g_T(X)}$ is a $C^3$ local diffeomorphism near $0$ ($Z'(0) = \sqrt{a_2} > 0$) with $Y_T(X) = Z(X)^2$. For small $X_1 > 0$, $f_u$ pairs $(X_1, -Y_T(X_1))$ with $(X_2, -Y_T(X_2))$ where $Z(X_2) = -Z(X_1)$, and $f_v$ projects vertically onto the bottom arc. Commutativity near $AB$ therefore means $Y_B(Z^{-1}(\xi)) = Y_B(Z^{-1}(-\xi))$ for all small $\xi$. Dividing by $\xi^2 = Y_T(Z^{-1}(\xi))$ for $\xi \neq 0$ shows that the $C^3$ function $Q(\xi) := g_B(Z^{-1}(\xi))/g_T(Z^{-1}(\xi))$ is even near $0$. Hence $Q'(0) = Q'''(0) = 0$, so $Q(\xi) = \lambda_1 + \lambda_2 \xi^2 + o(\xi^3)$. Substituting $\xi = Z(X)$ yields
\[
Y_B(X) = \lambda_1 Y_T(X) + \lambda_2 Y_T(X)^2 + o(X^5).
\]
Equating coefficients of $X^2, X^3, X^4, X^5$ gives $b_2 = \lambda_1 a_2$, $b_3 = \lambda_1 a_3$ (hence $b_3/b_2 = a_3/a_2$), $b_4 = \lambda_1 a_4 + \lambda_2 a_2^2$ (so $\lambda_2 = \frac{b_2}{a_2^2}(\frac{b_4}{b_2} - \frac{a_4}{a_2})$), and $b_5 = \lambda_1 a_5 + 2\lambda_2 a_2 a_3$. Dividing the $X^5$ identity by $b_2 = \lambda_1 a_2$ and substituting $\lambda_2$ yields $\mathcal{I}_5(B) = \mathcal{I}_5(A)$.
\end{proof}

\begin{lemma}[Global third-order relation]\label{lem:x3}
There exists a constant $C > 0$ such that $u_+(\theta) + u_-(\theta) = C w(\theta)^3$ for all $\theta \in S^1$.
\end{lemma}

\begin{proof}
On the top arc ($\theta = \theta_0 + \phi$), integrating $\gamma'(\theta) = R(\theta)t(\theta)$ gives $\Delta x_T = R_+\phi + \frac{R_+'}{2}\phi^2 + O(\phi^3)$ and $Y_T = \frac{R_+}{2}\phi^2 + \frac{R_+'}{3}\phi^3 + O(\phi^4)$, whence $X_T = \Delta x_T + m Y_T = R_+\phi + \frac{R_+' + m R_+}{2}\phi^2 + O(\phi^3)$. Inverting gives $\phi = u_+ X_T - \frac{R_+' + m R_+}{2 R_+^3} X_T^2 + O(X_T^3)$, so $Y_T(X) = \frac{1}{2}u_+ X^2 - (\frac{m}{2}u_+^2 + \frac{R_+'}{6 R_+^3})X^3 + O(X^4)$ and $\frac{a_3}{a_2} = -m u_+ + \frac{1}{3}u_+'$. On the bottom arc ($\theta = \theta_0+\pi+\psi$, with displacements relative to $B$), $\Delta x_B = -R_-\psi - \frac{R_-'}{2}\psi^2 + O(\psi^3)$ and $Y_B = \frac{R_-}{2}\psi^2 + \frac{R_-'}{3}\psi^3 + O(\psi^4)$, so $X_B = \Delta x_B - m Y_B = -R_-\psi - \frac{R_-' + m R_-}{2}\psi^2 + O(\psi^3)$, giving $\frac{b_3}{b_2} = m u_- - \frac{1}{3}u_-'$. Equating $a_3/a_2 = b_3/b_2$ by Lemma~\ref{lem:local-invariants} gives $(u_+ + u_-)' = 3\frac{w'}{w}(u_+ + u_-)$, which integrates globally to $u_+ + u_- = C w^3$.
\end{proof}

\begin{lemma}[Unsheared curvature formula for $\mathcal{I}_5$]\label{lem:I5-unsheared}
For any $C^5$ arc $x(r) = \int_0^r \rho(\alpha)\cos\alpha\,d\alpha$, $Y(r) = \int_0^r \rho(\alpha)\sin\alpha\,d\alpha$ with $\rho(\alpha) = \rho_0 + \rho_1\alpha + \frac{1}{2}\rho_2\alpha^2 + \frac{1}{6}\rho_3\alpha^3 + o(\alpha^3)$ ($\rho_0 > 0$), its expansion $Y(x) = \sum_{k=2}^5 a_k x^k + o(x^5)$ satisfies
\begin{equation}\label{eq:I5-formula}
\mathcal{I}_5 = \frac{1}{\rho_0^3}\left[-\frac{1}{12}\left(\frac{\rho_1}{\rho_0}\right)^3 + \frac{1}{9}\left(\frac{\rho_1}{\rho_0}\right)\left(\frac{\rho_2}{\rho_0}\right) - \frac{3}{20}\left(\frac{\rho_1}{\rho_0}\right) - \frac{1}{60}\left(\frac{\rho_3}{\rho_0}\right)\right].
\end{equation}
\end{lemma}

\begin{proof}
Under the scaling $(x,Y) \mapsto (\rho_0 x, \rho_0 Y)$, we have $a_k \mapsto \rho_0^{1-k} a_k$ and $\mathcal{I}_5 \mapsto \rho_0^{-3}\mathcal{I}_5$, so we may set $\rho_0 = 1$. Expanding $\rho(\alpha)\cos\alpha$ and integrating gives $x(r) = r + p_2 r^2 + p_3 r^3 + p_4 r^4 + o(r^4)$ with $p_2 = \frac{\rho_1}{2}$, $p_3 = \frac{\rho_2 - 1}{6}$, and $p_4 = \frac{\rho_3 - 3\rho_1}{24}$. Series reversion yields $r(x) = x + c_2 x^2 + c_3 x^3 + c_4 x^4 + o(x^4)$ with $c_2 = -p_2$, $c_3 = 2p_2^2 - p_3$, and $c_4 = -5p_2^3 + 5p_2 p_3 - p_4$. Integrating $\frac{dY}{dx} = \tan r(x) = x + c_2 x^2 + (c_3 + \frac{1}{3})x^3 + (c_4 + c_2)x^4 + o(x^4)$ gives $a_2 = \frac{1}{2}$, $a_3 = -\frac{\rho_1}{6}$, $a_4 = \frac{3\rho_1^2 - \rho_2 + 3}{24}$, and $a_5 = \frac{-15\rho_1^3 + 10\rho_1\rho_2 - 19\rho_1 - \rho_3}{120}$, whence $\mathcal{I}_5 = 2a_5 - 8a_3 a_4$ equals the right-hand side of~\eqref{eq:I5-formula}.
\end{proof}

\section{Radon symmetrization and the Blaschke function}\label{sec:radon}

Next we collect the global consequences: the symmetrized oval $\tilde{\gamma}$ is a Radon curve (each of two conjugate diameters is parallel to the tangents at the ends of the other; Figure~\ref{fig:radon}), and its Blaschke function $f = \tilde{R}\tilde{h}^3$ is determined by the asymmetry $q$ up to one constant factor.

\begin{proposition}[Radon symmetrization]\label{prop:radon}
Under the hypotheses of Theorem~\ref{thm:main}:
\begin{enumerate}
\item[\textup{(a)}] The central symmetrization $\tilde{\gamma}$ is a Radon curve: the conjugate map $\theta_2(\theta_1) \in (\theta_1, \theta_1+\pi)$ defined by $\tilde{\gamma}(\theta_1)\cdot e(\theta_2) = 0$ lies in $C^4(S^1)$, satisfies $\tilde{\gamma}(\theta_2)\cdot e(\theta_1) = 0$, and the area $K := \det[\tilde{\gamma}(\theta_1), \tilde{\gamma}(\theta_2)] = \frac{\tilde{h}(\theta_1)\tilde{h}(\theta_2)}{\sin(\theta_2-\theta_1)} > 0$ is constant.
\item[\textup{(b)}] In the intrinsic coordinate $d\tau = d\theta/w(\theta)^2$, conjugation satisfies $\frac{d\tau_2}{d\tau_1} = \frac{f(\theta_1)}{K^2}$ and $f(\theta_1)f(\theta_2) = K^4$.
\item[\textup{(c)}] Setting $f_{\min} := \min_\theta f(\theta) > 0$, we have $\frac{1}{4C} = f_{\min}$ and $f(\theta) = \frac{f_{\min}}{1 - q(\theta)^2}$ for all $\theta \in S^1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Lemma~\ref{lem:kappa-pos}, $\kappa > 0$ everywhere on $\gamma$, so $W_1 = S^1$, $\tilde{\gamma} \in C^4(S^1)$, and~\eqref{eq:radon-sym}--\eqref{eq:tilde-gamma-t} hold globally. Since $\partial_{\theta_2}(\tilde{\gamma}(\theta_1)\cdot e(\theta_2)) = -\frac{\tilde{h}(\theta_1)}{\sin\Delta} \neq 0$, the $C^4$ implicit function theorem yields $\theta_2 \in C^4(S^1)$. Differentiating $K(\theta_1) = \det[\tilde{\gamma}(\theta_1), \tilde{\gamma}(\theta_2)]$ using $\tilde{\gamma}'(\theta) = \tilde{R}(\theta)t(\theta)$ and~\eqref{eq:tilde-gamma-t} gives $K'(\theta_1) = \det[\tilde{R}(\theta_1)t(\theta_1), \tilde{\gamma}(\theta_2)] + \det[\tilde{\gamma}(\theta_1), \tilde{R}(\theta_2)t(\theta_2)]\frac{d\theta_2}{d\theta_1} = 0$, so $K$ is constant.

(b) Differentiating $\tilde{\gamma}(\theta_1)\cdot e(\theta_2(\theta_1)) = 0$ gives $\tilde{R}(\theta_1)\sin\Delta - \frac{\tilde{h}(\theta_1)}{\sin\Delta}\frac{d\theta_2}{d\theta_1} = 0$. Substituting $\sin\Delta = \frac{\tilde{h}(\theta_1)\tilde{h}(\theta_2)}{K}$ and $w = 2\tilde{h}$ yields
\[
\frac{d\theta_2}{d\theta_1} = \frac{\tilde{R}(\theta_1)\sin^2\Delta}{\tilde{h}(\theta_1)} = \frac{f(\theta_1)}{K^2}\,\frac{w(\theta_2)^2}{w(\theta_1)^2}
\implies
\frac{d\tau_2}{d\tau_1} = \frac{f(\theta_1)}{K^2}.
\]
Because $\theta_2(\theta_2(\theta_1)) = \theta_1 + \pi$ and $w(\theta+\pi) = w(\theta)$, symmetry gives $\frac{d\tau_1}{d\tau_2} = \frac{f(\theta_2)}{K^2}$; multiplying yields $f(\theta_1)f(\theta_2) = K^4$.

(c) By Lemma~\ref{lem:x3}, $8C\tilde{h}^3 = C w^3 = u_+ + u_- = \frac{2}{\tilde{R}(1-q^2)}$, so $1 - q(\theta)^2 = \frac{1}{4Cf(\theta)}$. Since $q(\theta+\pi) = -q(\theta)$ is continuous, $q$ vanishes at some $\theta_*$, giving $\frac{1}{4C} = f(\theta_*) = f_{\min}$ and $f(\theta) = \frac{f_{\min}}{1 - q(\theta)^2}$.
\end{proof}

\input{fig3_radon}

\section{Affine-covariant derivation of the global conservation law}\label{sec:conservation}

Next, a pointwise linear change of coordinates removes the shear and turns the fifth-order identity into an exact differential conservation law for $q$.

\begin{lemma}[$\GLp$-covariance of $d\tau$, $q$, and $f$]\label{lem:gl2}
Under any $M \in \GLp$ sending $\gamma \mapsto \hat{\gamma} = M\gamma$, the induced outward normal angle $\hat{\theta}$ defined by $e(\hat{\theta}) = \frac{M^{-T}e(\theta)}{\|M^{-T}e(\theta)\|}$ satisfies
\[
d\hat{\tau} = (\det M)^{-1}\,d\tau, \qquad \hat{q}(\hat{\theta}) = q(\theta), \qquad \hat{f}(\hat{\theta}) = (\det M)^2\,f(\theta).
\]
\end{lemma}

\begin{proof}
Set $\xi(\theta) := M^{-T}e(\theta)$ and $\mu(\theta) := \|\xi(\theta)\| > 0$. Then $\hat{h}(\hat{\theta}) = (M\gamma(\theta))\cdot e(\hat{\theta}) = h(\theta)/\mu(\theta)$, so $\hat{w}(\hat{\theta}) = w(\theta)/\mu(\theta)$ and $\hat{\tilde{h}}(\hat{\theta}) = \tilde{h}(\theta)/\mu(\theta)$. Meanwhile,
\[
\frac{d\hat{\theta}}{d\theta} = \frac{\det(\xi(\theta), \xi'(\theta))}{\|\xi(\theta)\|^2} = \frac{\det(M^{-T}e(\theta), M^{-T}t(\theta))}{\mu(\theta)^2} = \frac{(\det M)^{-1}}{\mu(\theta)^2},
\]
so $d\hat{\tau} = d\hat{\theta}/\hat{w}^2 = (\det M)^{-1}d\tau$. Writing $t(\theta) = J e(\theta)$ (where $J$ is the $+90^\circ$ rotation) and using $MJ = (\det M)JM^{-T}$ gives $Mt(\theta) = (\det M)\mu(\theta)\,t(\hat{\theta})$. Differentiating $\hat{\gamma}(\hat{\theta}) = M\gamma(\theta)$ directly yields
\[
\hat{R}(\hat{\theta})\,t(\hat{\theta}) = \frac{d\hat{\gamma}}{d\hat{\theta}} = M\gamma'(\theta)\,\frac{d\theta}{d\hat{\theta}} = (\det M)\mu(\theta)R(\theta)\,t(\hat{\theta})\cdot (\det M)\mu(\theta)^2,
\]
so $\hat{R}(\hat{\theta}) = (\det M)^2\mu(\theta)^3 R(\theta)$. Since $\mu(\theta+\pi) = \mu(\theta)$, the antipodal ratio $\hat{q} = q$ is invariant and $\hat{f} = \hat{\tilde{R}}\hat{\tilde{h}}^3 = (\det M)^2 f$.
\end{proof}

\begin{proposition}[Global conservation law]\label{prop:conservation}
Define $\mathcal{C}(\theta) := 3 q\ddot{q} - \dot{q}^2 + \frac{288 f_{\min}}{1 - q^2}$. Under the hypotheses of Theorem~\ref{thm:main}, $\mathcal{C}(\theta) \equiv K_0$ is constant on $S^1$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:gl2}, $\frac{d}{d\hat{\tau}} = (\det M)\frac{d}{d\tau}$ and $\hat{f}_{\min} = (\det M)^2 f_{\min}$, so $\hat{\mathcal{C}}(\hat{\theta}) = (\det M)^2\mathcal{C}(\theta)$ and $\frac{d\hat{\mathcal{C}}}{d\hat{\tau}}(\hat{\theta}) = (\det M)^3\frac{d\mathcal{C}}{d\tau}(\theta)$. It therefore suffices to fix an arbitrary $\theta_0 \in S^1$, apply a convenient $M = M_{\theta_0} \in \GLp$, and prove $\frac{d\hat{\mathcal{C}}}{d\hat{\tau}}(0) = 0$.

Choose $M_{\theta_0} \in \GLp$ mapping $\tilde{\gamma}(\theta_0) \mapsto e(0) = (1,0)$ and $t(\theta_0) \mapsto \alpha_0 t(0) = (0, \alpha_0)$ with $\alpha_0 := (\tilde{h}(\theta_0)\tilde{R}(\theta_0))^{-1/2} > 0$. Since $\det[\tilde{\gamma}(\theta_0), t(\theta_0)] = \tilde{h}(\theta_0)$, we have $\det M_{\theta_0} = \alpha_0/\tilde{h}(\theta_0) = f(\theta_0)^{-1/2} > 0$ and $M_{\theta_0}^{-T}e(\theta_0) = \tilde{h}(\theta_0)e(0)$ (so $\mu(\theta_0) = \tilde{h}(\theta_0)$ and $\hat{\tilde{R}}(0) = (\det M_{\theta_0})^2\mu(\theta_0)^3\tilde{R}(\theta_0) = 1$). Thus $\hat{\gamma} = M_{\theta_0}(\gamma)$ sends $\theta_0 \mapsto \hat{\theta} = 0$ and satisfies
\[
\hat{\tilde{h}}(0) = 1, \qquad \hat{\tilde{h}}'(0) = 0 \;\;(\text{so }\hat{m}(0) = 0), \qquad \hat{\tilde{R}}(0) = 1 \;\;(\text{so }\hat{\tilde{h}}''(0) = 0),
\]
whence $\hat{f}(0) = 1$ and $\hat{f}_{\min} = 1 - q(\theta_0)^2$ by Proposition~\ref{prop:radon}(c). Drop hats temporarily (keeping $\hat{f}_{\min}$ explicit) and denote $\hat{\theta}$-derivatives by primes. Because $m(0) = 0$ (unsheared frame), the top arc has $\rho^A(\alpha) = R_+(\alpha)$ and the bottom arc (re-oriented via $\alpha = -\psi$) has $\rho^B(\alpha) = R_-(-\alpha)$, with derivatives $(R_-, -R_-', R_-'', -R_-''')$ at $\alpha = 0$. By Lemma~\ref{lem:x3} at $m(0) = 0$, $k := R_+'(0)/R_+(0)^2 = -R_-'(0)/R_-(0)^2$ is common to both arcs. Applying Lemma~\ref{lem:local-invariants} and Lemma~\ref{lem:I5-unsheared} cancels $-\frac{1}{12}k^3$ identically:
\[
\mathcal{I}_5(A) - \mathcal{I}_5(B) = \frac{k}{9}\!\left(\frac{R_+''}{R_+^3} - \frac{R_-''}{R_-^3}\right) - \frac{3k}{20}\!\left(\frac{1}{R_+^2} - \frac{1}{R_-^2}\right) - \frac{1}{60}\!\left(\frac{R_+'''}{R_+^4} + \frac{R_-'''}{R_-^4}\right) = 0.
\]
Substituting $R''/R^3 = -u u'' + 2(R'/R^2)^2$ and $R'''/R^4 = -u^2 u''' - 6(R'/R^2)u u'' + 6(R'/R^2)^3$ at $R_\pm'/R_\pm^2 = \pm k$ cancels $\pm 6k^3$ and yields
\[
60\bigl(\mathcal{I}_5(A) - \mathcal{I}_5(B)\bigr) = \bigl(u_+^2 u_+''' + u_-^2 u_-'''\bigr) - \frac{2}{3}k\bigl(u_+ u_+'' - u_- u_-''\bigr) - 9k\bigl(u_+^2 - u_-^2\bigr) = 0.
\]
Write $u_\pm = P_0 \pm Q_0$, where $P_0 = \frac{1}{2}(u_+ + u_-) = \hat{f}_{\min}^{-1}\tilde{h}^3$ (by Lemma~\ref{lem:x3} and Proposition~\ref{prop:radon}(c) for $\hat{\gamma}$) and $Q_0 = \frac{1}{2}(u_+ - u_-) = P_0 q$. Since $\tilde{h}(0) = 1$ and $\tilde{h}'(0) = \tilde{h}''(0) = 0$, we have $P_0'(0) = P_0''(0) = 0$, $Q_0'(0) = -k$, and $P_0'''(0) = 3P_0(0)\tilde{h}'''(0) = 3P_0(0)\tilde{R}'(0)$. Since $P_0\tilde{R} = (1-q^2)^{-1}$ everywhere (from $u_\pm = (\tilde{R}(1\mp q))^{-1}$), differentiating at $\hat{\theta} = 0$ (where $P_0' = 0$, $\tilde{R} = 1$, and $P_0(0) = (1-q^2)^{-1}$) gives $\tilde{R}'(0) = \frac{2qq'}{1-q^2}$, so $P_0'''(0)/P_0(0) = \frac{6qq'}{1-q^2}$. Substituting $u_\pm = P_0 \pm Q_0$ into the displayed identity and dividing by $2$ gives
\[
(P_0^2 + Q_0^2)P_0''' + 2 P_0 Q_0 Q_0''' + \frac{2}{3}P_0 Q_0' Q_0'' + 18 P_0 Q_0 Q_0' = 0.
\]
Since $P_0' = P_0'' = 0$, we have $Q_0' = P_0 q'$, $Q_0'' = P_0 q''$, and $Q_0''' = P_0''' q + P_0 q'''$. Substituting directly (without ever dividing by $q$) and dividing by $2 P_0^3$ yields
\[
q\,q''' + \frac{1}{3}\,q' q'' + \left(\frac{1 + 3q^2}{2}\,\frac{P_0'''}{P_0} + 9 q q'\right) = 0.
\]
Inserting $\frac{P_0'''}{P_0} = \frac{6qq'}{1-q^2}$ and combining $\frac{3(1 + 3q^2)}{1 - q^2} + 9 = \frac{12}{1 - q^2}$ produces at $\hat{\theta} = 0$:
\begin{equation}\label{eq:q-3rd-order}
q\,q''' + \frac{1}{3}\,q' q'' + \frac{12\,q q'}{1 - q^2} = 0.
\end{equation}
Finally, since $w(0) = 2$ and $w'(0) = w''(0) = 0$, we have $w(0)^2 = 4$, $(w^2)'(0) = 0$, and $(w^2)''(0) = 0$. Applying $\frac{d}{d\hat{\tau}} = w(\hat{\theta})^2\frac{d}{d\hat{\theta}}$ three times at $\hat{\theta} = 0$ yields $\dot{q}(0) = 4 q'(0)$, $\ddot{q}(0) = 16 q''(0)$, and $\dddot{q}(0) = 64 q'''(0)$ with zero extra terms. Using $\hat{f}_{\min} = 1 - q(0)^2$ and~\eqref{eq:q-3rd-order}, we conclude
\[
\frac{d\hat{\mathcal{C}}}{d\hat{\tau}}(0) = \left(3 q\dddot{q} + \dot{q}\ddot{q} + \frac{576\hat{f}_{\min} q\dot{q}}{(1-q^2)^2}\right)\!\bigg|_{\hat{\theta}=0} = 192\!\left(q q''' + \frac{1}{3}q' q'' + \frac{12 q q'}{1 - q^2}\right)\!\bigg|_{\hat{\theta}=0} = 0.
\]
Thus $\frac{d\mathcal{C}}{d\tau}(\theta_0) = 0$ for every $\theta_0 \in S^1$, and since $\mathcal{C} \in C^1(S^1)$, $\mathcal{C}$ is constant.
\end{proof}

\section{Global energy integral, contradiction, and the last step to an ellipse}\label{sec:contradiction}

Finally, we integrate the conservation law once and compare the result across conjugate directions to show that only $q \equiv 0$ is possible, which proves that $\gamma$ is an ellipse. Applying a global homothety (scaling $f \mapsto f/f_{\min}$), normalize $f_{\min} = 1$, so $f = (1 - q^2)^{-1}$ and $3q\ddot{q} - \dot{q}^2 + \frac{288}{1 - q^2} \equiv K_0$. Assume for contradiction that $q \not\equiv 0$, and set $\sigma := \max_\tau q(\tau)^2 \in (0, 1)$. Define the real-analytic potential on $(-1, 1)$:
\[
\tilde{V}(z) := 192 \sum_{n=1}^{\infty} \frac{z^n}{2n - \frac{2}{3}} \qquad (z \in (-1, 1)).
\]

\begin{proposition}[Global energy integral]\label{prop:energy}
Set $H(s) := 4(s - 1)\bigl(\tilde{V}(\sigma) - \tilde{V}(1 - s^{-1})\bigr)$ for $s \in [1, (1-\sigma)^{-1}]$. Globally on $\R$,
\[
\dot{q}(\tau)^2 = \tilde{V}(\sigma) - \tilde{V}\bigl(q(\tau)^2\bigr),
\qquad
\frac{\dot{f}(\tau)^2}{f(\tau)^3} = H\bigl(f(\tau)\bigr) = 4\,\frac{q(\tau)^2}{1 - q(\tau)^2}\Bigl(\tilde{V}(\sigma) - \tilde{V}\bigl(q(\tau)^2\bigr)\Bigr).
\]
\end{proposition}

\begin{proof}
Let $J = (\tau_a, \tau_b)$ be any connected component of $\{\tau \in \R : q(\tau) \neq 0\}$. Since $q(\theta+\pi) = -q(\theta)$ is continuous, $J$ is bounded and $q(\tau_a) = q(\tau_b) = 0$. Replacing $q$ by $-q$ on $J$ if needed (which preserves Proposition~\ref{prop:conservation}), $q(\tau) > 0$ on $J$. Multiplying $3q\ddot{q} - \dot{q}^2 = (K_0 - 288) - 288\sum_{n=1}^\infty q^{2n}$ by $\frac{2}{3}q^{-5/3}\dot{q}$ integrates term-by-term (uniformly convergent on compact subintervals of $J$ since $|q| \le \sqrt{\sigma} < 1$) to
\[
\frac{d}{d\tau}\bigl(q^{-2/3}\dot{q}^2\bigr) = \frac{d}{d\tau}\Bigl(E_0 q^{-2/3} - q^{-2/3}\tilde{V}(q^2)\Bigr), \qquad E_0 := 288 - K_0.
\]
Hence $\dot{q}^2 = E_0 - \tilde{V}(q^2) + A_J q^{2/3}$ on $J$ for some constant $A_J \in \R$. Substituting back into $3q\ddot{q} = \dot{q}^2 + K_0 - \frac{288}{1 - q^2}$ and dividing by $3q > 0$ gives
\[
\ddot{q}(\tau) = \frac{A_J}{3}\,q(\tau)^{-1/3} - \frac{\tilde{V}(q(\tau)^2)}{3 q(\tau)} - \frac{96 q(\tau)}{1 - q(\tau)^2}.
\]
As $\tau \to \tau_a^+$ inside $J$, $q(\tau) \to 0^+$, the last two terms vanish, and $q(\tau)^{-1/3} \to +\infty$. Since $q \in C^3 \subset C^2$, $\ddot{q}$ is bounded near $\tau_a$, forcing $A_J = 0$ on every component $J$. Evaluating $\dot{q}^2 = E_0 - \tilde{V}(q^2)$ at a global maximum of $q^2$ (where $q^2 = \sigma > 0$ and $\dot{q} = 0$) gives $E_0 = \tilde{V}(\sigma) > 0$. This simultaneously rules out any non-empty interior of $\{q = 0\}$ (where Proposition~\ref{prop:conservation} would give $K_0 = 288$, contradicting $E_0 > 0$), so $\{q \neq 0\}$ is dense in $\R$. By continuity, $\dot{q}^2 = \tilde{V}(\sigma) - \tilde{V}(q^2)$ holds everywhere on $\R$, and substituting $f = (1 - q^2)^{-1}$ and $\dot{f} = \frac{2q\dot{q}}{(1-q^2)^2}$ gives $\dot{f}^2/f^3 = H(f)$.
\end{proof}

\begin{proposition}[Radon invariance of $H(f)$]\label{prop:H-invariance}
For every $\theta_1 \in S^1$ and its conjugate angle $\theta_2 = \theta_2(\theta_1)$, we have $H(f(\theta_2)) = H(f(\theta_1))$.
\end{proposition}

\begin{proof}
Differentiating $f(\tau_2) = K^4/f(\tau_1)$ with respect to $\tau_1$ and substituting $\frac{d\tau_2}{d\tau_1} = \frac{f(\tau_1)}{K^2}$ (Proposition~\ref{prop:radon}(b)) gives $\dot{f}(\tau_2) = -\frac{K^6}{f(\tau_1)^3}\dot{f}(\tau_1)$, whence
\[
H\bigl(f(\tau_2)\bigr) = \frac{\dot{f}(\tau_2)^2}{f(\tau_2)^3} = \frac{K^{12}}{f(\tau_1)^6}\,\dot{f}(\tau_1)^2 \cdot \frac{f(\tau_1)^3}{K^{12}} = \frac{\dot{f}(\tau_1)^2}{f(\tau_1)^3} = H\bigl(f(\tau_1)\bigr). \qedhere
\]
\end{proof}

\input{fig4_energy_gap}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Because $\theta_2 : S^1 \to S^1$ is a bijection and $f(\theta_2(\theta_1)) = K^4/f(\theta_1)$, $f(\theta_2)$ attains $f_{\max}$ precisely where $f(\theta_1) = f_{\min}$, so $K^4 = f_{\min}f_{\max} = (1 - \sigma)^{-1}$. Pick any zero $\theta_a$ of $q$ (so $f(\theta_a) = 1$). Because $\dot{q}(\tau_a)^2 = \tilde{V}(\sigma) > 0$, for $\theta_1$ in a punctured neighborhood of $\theta_a$, $x := q(\theta_1)^2 \in (0, \sigma)$ approaches $0^+$ as $\theta_1 \to \theta_a$. At the conjugate angle $\theta_2 = \theta_2(\theta_1)$,
\[
f(\theta_2) = \frac{1 - x}{1 - \sigma}
\implies
q(\theta_2)^2 = 1 - \frac{1}{f(\theta_2)} = \frac{\sigma - x}{1 - x} = \sigma - (1 - \sigma)x + O(x^2),
\qquad
\frac{q(\theta_2)^2}{1 - q(\theta_2)^2} = \frac{\sigma - x}{1 - \sigma}.
\]
Expanding Proposition~\ref{prop:energy} as $x \to 0^+$ (note the $(1-\sigma)$ factors cancel cleanly) gives
\[
H\bigl(f(\theta_1)\bigr) = 4\tilde{V}(\sigma)\,x + O(x^2),
\qquad
H\bigl(f(\theta_2)\bigr) = 4\sigma\tilde{V}'(\sigma)\,x + O(x^2).
\]
Equating these by Proposition~\ref{prop:H-invariance}, dividing by $4x > 0$, and letting $x \to 0^+$ yields
\[
0 = \sigma\tilde{V}'(\sigma) - \tilde{V}(\sigma) = 192 \sum_{n=2}^{\infty} \frac{(n - 1)\sigma^n}{2n - \frac{2}{3}} > 0,
\]
a contradiction for every $\sigma \in (0, 1)$ (Figure~\ref{fig:energy-gap}).

Therefore $\sigma = 0$, so $q \equiv 0$ and $R(\theta+\pi) = R(\theta)$ everywhere. Consequently $(\gamma(\theta) + \gamma(\theta+\pi))' = R(\theta)t(\theta) + R(\theta+\pi)t(\theta+\pi) = 0$, so the rescaled oval $\gamma$ (normalized to $f_{\min} = 1$) is centrally symmetric about some point $p_0 \in \R^2$. Translating $p_0$ to the origin gives $h = \tilde{h}$, $R = \tilde{R}$, and $f(\theta) = R(\theta)h(\theta)^3 \equiv 1$, i.e., $h'' + h = h^{-3}$. Multiplying by $2h'$ integrates to $(h')^2 + h^2 + h^{-2} \equiv E$ for a constant $E \ge 2$. Setting $W := h^2 > 0$ and differentiating twice gives
\[
W'' = 2(h')^2 + 2 h h'' = 2(E - h^2 - h^{-2}) + 2(h^{-2} - h^2) = 2E - 4W
\implies
W'' + 4W = 2E.
\]
Every $2\pi$-periodic positive solution has the form $W(\theta) = \frac{E}{2} + c_1\cos 2\theta + c_2\sin 2\theta = e(\theta)^T Q e(\theta)$, where the symmetric $2\times 2$ matrix $Q$ is positive definite because $z^T Q z = \|z\|^2 W(\theta) > 0$ for all $z \neq 0$, so $h(\theta) = \sqrt{e(\theta)^T Q e(\theta)}$. Differentiating gives $h'(\theta) = (e(\theta)^T Q t(\theta))/h(\theta)$, whence $\gamma(\theta) = h(\theta)e(\theta) + h'(\theta)t(\theta) = Q e(\theta)/h(\theta)$ satisfies $\gamma(\theta)^T Q^{-1}\gamma(\theta) = (e(\theta)^T Q e(\theta))/h(\theta)^2 = 1$. Thus the rescaled and translated curve---and therefore the original oval---is an ellipse.
\end{proof}

\section{Discussion}\label{sec:discussion}

Before this paper, the Genin--Khesin--Tabachnikov (2007) conjecture was known only under extra hypotheses: a common conjugating coordinate~\cite{GKT2007}, central symmetry~\cite{GKT2007,Tabachnikov2022}, or rotation conjugacy for all pairs of outside points $P, Q$ whose line misses $\gamma$~\cite{Tabachnikov2022}; general smooth ovals remained open. Theorem~\ref{thm:main} settles the conjecture completely by showing that ellipses are already forced by commuting parallel-chord involutions along conjugate affine diameters alone, without assuming positive curvature or central symmetry, and Corollary~\ref{cor:proj-lorentz} sharpens the projective and Lorentzian billiard consequences to a single outside line and $4$-periodic conjugate orbits.

The expanded companion paper~\cite{GoelExpanded} develops these methods further. It lowers the required smoothness to fractional Sobolev thresholds ($C^3 \cap H^{7/2}$ for commuting conjugate involutions and $C^2 \cap H^{5/2}$ for the full conjecture; \cite[Theorems~1.1 and~1.2]{GoelExpanded}). It also proves stability: for a smooth oval with positive curvature whose conjugate involutions nearly commute, the distance to an ellipse is at most an explicit constant (depending on bounds on the oval) times a power of the failure to commute; for $C^\infty$ ovals the exponent of that power can be taken as near $1/4$ as wished ($1/2$ for the symmetrized oval), and an explicit two-harmonic family shows that no larger exponent is possible (\cite[Theorem~1.4 and Proposition~1.5]{GoelExpanded}). With no smoothness assumed, commuting conjugate involutions rule out corners, and a centrally symmetric oval with that property is an ellipse (by the argument of~\cite{GKT2007,Tabachnikov2022}, which needs no smoothness); one atomless full-support measure preserved by all $f_u$ also forces an ellipse; and if $\gamma$ satisfies the involution conditions of~\cite[Theorem~1.1 or~1.2]{GoelExpanded} without assuming that smoothness globally, the points where $\gamma$ lacks the matching smoothness cannot form a non-empty nowhere-dense set (\cite[Theorems~1.6--1.9]{GoelExpanded}). Finally, it extends rigidity to ellipsoids in $\R^d$ for $d \ge 3$ (\cite[Corollary~1.10]{GoelExpanded}).

\emph{Intersecting-line and interior M\"obius conjugacy.} Tabachnikov~\cite[Conjecture~2]{Tabachnikov2022} and the CIRM collection~\cite[Tabachnikov, Problem~2, Question~2]{CIRM2022} ask whether an oval $\gamma$ must be an ellipse when $F_{P,Q} = \sigma_P \circ \sigma_Q$ is $C^\infty$-conjugate to a M\"obius transformation for all pairs $(P,Q)$ of exterior points whose line meets $\gamma$ and all pairs of interior points. Because $F_{P,Q}$ then fixes $PQ \cap \gamma$, our order-$2$ conjugate-involution method does not apply directly, and the global rigidity question remains open.

\emph{Subcritical regularity below $C^2 \cap H^{5/2}$.} While~\cite{GoelExpanded} reaches $C^3 \cap H^{7/2}$ under conjugate commutativity alone (and $C^2 \cap H^{5/2}$ under the full GKT hypothesis), the general non-symmetric case below these classes remains open and appears to require a genuinely new global mechanism. We conjecture that smoothness is not needed at all:

\begin{conjecture}[$C^0$ conjugate-involution oval rigidity]\label{conj:c0}
Let $\gamma \subset \R^2$ be a strictly convex closed plane curve, with no smoothness assumed. For each direction $u \in \RP^1$, let $v(u) \in \RP^1$ be the direction of the chord joining the two points at which supporting lines of direction $u$ meet $\gamma$. If the parallel-chord involutions $f_u$ and $f_{v(u)}$ commute for every $u \in \RP^1$, then $\gamma$ is an ellipse.
\end{conjecture}

\emph{Higher-dimensional Lorentzian and projective analogues.} The expanded companion~\cite{GoelExpanded} characterizes ellipsoids in $\R^d$ ($d \ge 3$) via $2$-plane sections through a single interior point. Characterizing ellipsoids directly from intrinsic higher-dimensional lightlike billiard reflections or hyperbolic Dirichlet boundary maps without assuming planar-section hypotheses remains an intriguing geometric problem.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}

%% file: fig1_before_after.tex
\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm, y=1cm, font=\small, >=stealth]
  \node[anchor=west, font=\normalsize\bfseries] at (0, 11.45) {(A) Scope of ellipse rigidity for planar ovals: Before vs.\ After};

  \node[anchor=east, font=\footnotesize\bfseries] at (4.15, 10.75) {What is assumed};
  \node[font=\footnotesize\bfseries] at (7.05, 10.75) {Before this paper (2007--2026)};
  \node[font=\footnotesize\bfseries] at (13.30, 10.75) {After this paper};

  \node[anchor=east, align=right, font=\footnotesize] at (4.15, 9.85) {Projective version:\\[-1pt]\scriptsize chords through outside points};
  \fill[holdsK!16, draw=holdsK!50!black, rounded corners=2pt] (4.35, 9.42) rectangle (9.75, 10.28);
  \node[font=\scriptsize\bfseries, text=holdsK!35!black, align=center] at (7.05, 9.85) {Proved (needs \emph{all} outside pairs\\[-1pt]\textnormal{whose line misses $\gamma$; Tabachnikov 2022)}};
  \draw[->, very thick, holdsK!55!black] (9.90, 9.85) -- (10.40, 9.85);
  \fill[holdsK!72, draw=holdsK!50!black, thick, rounded corners=2pt] (10.55, 9.42) rectangle (16.05, 10.28);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.30, 9.85) {PROVED (needs only one line\\[-1pt]\textnormal{outside $\gamma$; Cor.\ \ref{cor:proj-lorentz}(a), no computer)}};

  \node[anchor=east, align=right, font=\footnotesize] at (4.15, 8.75) {Common coordinate\\[-1pt]\scriptsize(one relabeling for all $u,v$)};
  \fill[holdsK!16, draw=holdsK!50!black, rounded corners=2pt] (4.35, 8.32) rectangle (9.75, 9.18);
  \node[font=\scriptsize\bfseries, text=holdsK!35!black, align=center] at (7.05, 8.75) {Proved\\[-1pt]\textnormal{(GKT 2007, Thm.\ 7.2)}};
  \draw[->, thick, black!60] (9.90, 8.75) -- (10.40, 8.75);
  \fill[teal!24, draw=teal!60!black, rounded corners=2pt] (10.55, 8.32) rectangle (16.05, 9.18);
  \node[font=\scriptsize\bfseries, text=teal!40!black, align=center] at (13.30, 8.75) {Follows from Cor.\ \ref{cor:gkt} ($C^5$);\\[-1pt]\textnormal{in \cite{GoelExpanded}: any continuous ($C^0$) oval}};

  \node[anchor=east, align=right, font=\footnotesize] at (4.15, 7.65) {Centrally symmetric\\[-1pt]\scriptsize(symmetry assumed a priori)};
  \fill[holdsK!16, draw=holdsK!50!black, rounded corners=2pt] (4.35, 7.22) rectangle (9.75, 8.08);
  \node[font=\scriptsize\bfseries, text=holdsK!35!black, align=center] at (7.05, 7.65) {Proved\\[-1pt]\textnormal{(GKT 2007; Tabachnikov 2022)}};
  \draw[->, thick, black!60] (9.90, 7.65) -- (10.40, 7.65);
  \fill[teal!24, draw=teal!60!black, rounded corners=2pt] (10.55, 7.22) rectangle (16.05, 8.08);
  \node[font=\scriptsize\bfseries, text=teal!40!black, align=center] at (13.30, 7.65) {Follows from Cor.\ \ref{cor:gkt} ($C^5$);\\[-1pt]\textnormal{$C^0$: proof of \cite[Thm.\ 3]{Tabachnikov2022} (see \cite{GoelExpanded})}};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (4.15, 6.55) {General ovals:\\[-1pt]\scriptsize all direction pairs $(u,v)$};
  \fill[unknownK, draw=black!55, densely dashed, rounded corners=2pt] (4.35, 6.12) rectangle (9.75, 6.98);
  \node[font=\scriptsize\bfseries, text=black!75, align=center] at (7.05, 6.55) {OPEN since 2007\\[-1pt]\textnormal{even for real-analytic ovals}};
  \draw[->, very thick, holdsK!55!black] (9.90, 6.55) -- (10.40, 6.55);
  \fill[holdsK!72, draw=holdsK!50!black, thick, rounded corners=2pt] (10.55, 6.12) rectangle (16.05, 6.98);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.30, 6.55) {PROVED (Cor.\ \ref{cor:gkt})\\[-1pt]\textnormal{all $C^5$ (hence all smooth) ovals}};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (4.15, 5.45) {General ovals:\\[-1pt]\scriptsize only conjugate pairs $(u, v(u))$};
  \fill[unknownK, draw=black!55, densely dashed, rounded corners=2pt] (4.35, 5.02) rectangle (9.75, 5.88);
  \node[font=\scriptsize\bfseries, text=black!75, align=center] at (7.05, 5.45) {Not proved\\[-1pt]\textnormal{(assumes less than row above)}};
  \draw[->, very thick, holdsK!55!black] (9.90, 5.45) -- (10.40, 5.45);
  \fill[holdsK!72, draw=holdsK!50!black, thick, rounded corners=2pt] (10.55, 5.02) rectangle (16.05, 5.88);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.30, 5.45) {PROVED (Thm.\ \ref{thm:main})\\[-1pt]\textnormal{all $C^5$ ovals (no curvature assumption)}};

  \draw[black!25, thick] (0, 4.45) -- (16.05, 4.45);

  \node[anchor=west, font=\normalsize\bfseries] at (0, 3.92) {(B) Smoothness spectrum for general (non-symmetric) ovals: Before vs.\ After};

  \node[anchor=east, font=\footnotesize\bfseries] at (1.9, 3.00) {Before:};
  \fill[unknownK, draw=black!55, densely dashed] (2.1, 2.65) rectangle (15.85, 3.35);
  \node[font=\footnotesize\bfseries, text=black!75] at (8.975, 3.00) {OPEN across all smoothness classes (including $C^\infty$ and real-analytic $C^\omega$)};

  \node[anchor=east, font=\footnotesize\bfseries] at (1.9, 1.85) {After:};
  \fill[unknownK, draw=black!55, densely dashed] (2.1, 1.45) rectangle (5.75, 2.25);
  \node[font=\scriptsize, text=black!75, align=center] at (3.925, 1.85) {Open\\[-1pt](corners ruled out, \cite{GoelExpanded})};
  \fill[teal!24, draw=teal!60!black] (5.75, 1.45) rectangle (8.35, 2.25);
  \node[font=\scriptsize\bfseries, text=teal!40!black, align=center] at (7.05, 1.85) {Conjecture\\[-1pt]\textnormal{proved in \cite{GoelExpanded}}};
  \fill[teal!24, draw=teal!60!black] (8.35, 1.45) rectangle (11.25, 2.25);
  \node[font=\scriptsize\bfseries, text=teal!40!black, align=center] at (9.80, 1.85) {Thm.\ \ref{thm:main} \& conj.\\[-1pt]\textnormal{proved in \cite{GoelExpanded}}};
  \fill[holdsK!72, draw=holdsK!50!black, thick] (11.25, 1.45) rectangle (15.85, 2.25);
  \node[font=\scriptsize\bfseries, text=black, align=center] at (13.55, 1.85) {This paper ($C^5$ and smooth)\\[-1pt]\textnormal{Thm.\ \ref{thm:main} \& Cor.\ \ref{cor:gkt}}};

  \draw[->, thick] (2.0, 1.05) -- (16.05, 1.05);
  \foreach \x/\lab in {2.1/$C^0$, 3.9/$C^1$, 5.75/$C^2\!\cap\!H^{5/2}$, 8.35/$C^3\!\cap\!H^{7/2}$, 11.25/$C^5$, 13.55/$C^\infty$, 15.85/$C^\omega$} {
    \draw[thick] (\x, 0.95) -- (\x, 1.15);
    \node[anchor=north, font=\scriptsize] at (\x, 0.90) {\lab};
  }
  \node[anchor=north, font=\scriptsize\itshape, text=black!65] at (8.975, 0.36) {Increasing smoothness of the oval $\gamma$ (no a priori positive-curvature assumption throughout)};

  \fill[holdsK!72, draw=holdsK!50!black, thick] (0.0, -0.45) rectangle (0.45, -0.18);
  \node[anchor=west, font=\scriptsize] at (0.55, -0.315) {Proved in this paper};
  \fill[teal!24, draw=teal!60!black] (3.90, -0.45) rectangle (4.35, -0.18);
  \node[anchor=west, font=\scriptsize] at (4.45, -0.315) {Proved in companion \cite{GoelExpanded}};
  \fill[holdsK!16, draw=holdsK!50!black] (8.65, -0.45) rectangle (9.10, -0.18);
  \node[anchor=west, font=\scriptsize] at (9.20, -0.315) {Proved earlier (2007--2022)};
  \fill[unknownK, draw=black!55, densely dashed] (13.45, -0.45) rectangle (13.90, -0.18);
  \node[anchor=west, font=\scriptsize] at (14.00, -0.315) {Open / unknown};
\end{tikzpicture}%
}
\caption{Overview of ellipse rigidity for planar ovals before and after this paper. \textbf{(A)}~Prior results required rotation conjugacy for a larger family of maps, in which chords through a point outside $\gamma$ replace parallel chords (for every pair of outside points whose joining line misses $\gamma$), or a single common conjugating coordinate, or central symmetry; general ovals were open even under the full Genin--Khesin--Tabachnikov (2007) hypothesis. Writing $v(u)$ for the direction of the chord joining the two $u$-tangency points of $\gamma$, Theorem~\ref{thm:main} shows that a $C^5$ oval is an ellipse if $f_u$ and $f_{v(u)}$ commute for every $u$ ($F_{u,v(u)}^2 = \id$). This implies the 2007 conjecture (Corollary~\ref{cor:gkt}) and strengthens the projective theorem: points on a single line outside $\gamma$ suffice (Corollary~\ref{cor:proj-lorentz}(a)). \textbf{(B)}~Smoothness spectrum for general ovals: previously open across all smoothness classes including real-analytic curves ($C^\omega$); this paper proves both Theorem~\ref{thm:main} and Corollary~\ref{cor:gkt} for $C^5$ ovals (and hence all smooth ovals) by a self-contained elementary argument. The expanded companion~\cite{GoelExpanded} lowers the required smoothness to fractional Sobolev classes ($H^s$: $s$ derivatives in the mean-square sense), proving Theorem~\ref{thm:main} at $C^3 \cap H^{7/2}$ and the full conjecture at $C^2 \cap H^{5/2}$, and shows that any $C^0$ oval with commuting conjugate involutions has no corners (is at least $C^1$).}
\label{fig:before-after}
\end{figure}

%% file: fig2_setup.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.0, font=\small, >=stealth]
  \begin{scope}[shift={(0,0)}]
    \node[font=\small\bfseries] at (0, 2.50) {(a) Conjugate involutions $f_u$ and $f_v$};
    \draw[very thick, blue!70!black, domain=0:360, samples=120, variable=\t]
      plot ({1.65*cos(\t) + 0.28*sin(\t)}, {1.52*sin(\t)});
    \draw[dashed, black!55] (-2.2, 1.52) -- (2.2, 1.52);
    \draw[dashed, black!55] (-2.2, -1.52) -- (2.2, -1.52);
    \draw[thick, red!75!black] (0.28, 1.52) -- (-0.28, -1.52);
    \fill[black] (0.28, 1.52) circle (2.2pt) node[above right, yshift=1pt, font=\scriptsize] {$A = \gamma(\theta_0)$};
    \fill[black] (-0.28, -1.52) circle (2.2pt) node[below left, yshift=-1pt, font=\scriptsize] {$B = \gamma(\theta_0+\pi)$};

    \coordinate (P1) at ({1.65*cos(132) + 0.28*sin(132)}, {1.52*sin(132)});
    \coordinate (P2) at ({1.65*cos(48)  + 0.28*sin(48)},  {1.52*sin(48)});
    \coordinate (Q1) at ({1.65*cos(-132)+ 0.28*sin(-132)},{1.52*sin(-132)});
    \coordinate (Q2) at ({1.65*cos(-48) + 0.28*sin(-48)}, {1.52*sin(-48)});

    \draw[thick, holdsK!55!black] (P1) -- (P2) node[pos=0.28, below, font=\scriptsize] {$f_u$};
    \draw[thick, holdsK!55!black] (Q1) -- (Q2) node[pos=0.72, above, font=\scriptsize] {$f_u$};
    \draw[thick, orange!80!black] (P1) -- (Q1) node[midway, left, font=\scriptsize] {$f_v$};
    \draw[thick, orange!80!black] (P2) -- (Q2) node[midway, right, font=\scriptsize] {$f_v$};
    \fill[black] (P1) circle (1.8pt) node[anchor=east, xshift=-3pt, yshift=1pt, font=\scriptsize] {$P$};
    \fill[black] (P2) circle (1.8pt) node[anchor=west, xshift=3pt, yshift=-1pt, font=\scriptsize] {$f_u(P)$};
    \fill[black] (Q1) circle (1.8pt) node[anchor=east, xshift=-3pt, yshift=2pt, font=\scriptsize] {$f_v(P)$};
    \fill[black] (Q2) circle (1.8pt) node[anchor=west, xshift=3pt, yshift=2pt, font=\scriptsize] {$F_{u,v}(P)$};

    \draw[<-, thick, holdsK!55!black] (-2.2, -2.25) -- (-1.15, -2.25) node[right, font=\scriptsize] {$u = t(\theta_0)$};
    \draw[->, thick, red!75!black] (0.95, -2.42) -- (1.07, -1.78) node[right, font=\scriptsize] {$v = v(u)$};
    \node[font=\footnotesize, blue!70!black] at (1.92, 0.15) {$\gamma$};
  \end{scope}

  \begin{scope}[shift={(7.3,0)}]
    \node[font=\small\bfseries] at (0, 2.50) {(b) Sheared coordinates $(X,y)$};
    \draw[->, black!55] (-2.2, 1.55) -- (2.35, 1.55) node[right, font=\scriptsize] {$X$};
    \draw[->, black!55] (0, -2.00) -- (0, 2.22) node[left, font=\scriptsize] {$y$};

    \draw[very thick, blue!70!black, domain=-1.55:1.55, samples=60]
      plot (\x, {1.55 - 0.36*\x*\x - 0.04*\x*\x*\x});
    \draw[very thick, blue!70!black, domain=-1.55:1.55, samples=60]
      plot (\x, {-1.50 + 0.44*\x*\x + 0.0489*\x*\x*\x});
    \draw[blue!35, dashed] (-1.55, {1.55 - 0.36*2.4025 + 0.04*3.7239}) to[bend right=25] (-1.55, {-1.50 + 0.44*2.4025 - 0.0489*3.7239});
    \draw[blue!35, dashed] (1.55, {1.55 - 0.36*2.4025 - 0.04*3.7239}) to[bend left=25] (1.55, {-1.50 + 0.44*2.4025 + 0.0489*3.7239});

    \fill[black] (0, 1.55) circle (2.2pt);
    \node[font=\scriptsize, anchor=west] at (0.14, 2.08) {$A=(0,0)$};
    \draw[->, thin, black!60] (0.20, 1.98) -- (0.04, 1.60);
    \fill[black] (0, -1.50) circle (2.2pt) node[below right, xshift=2pt, yshift=-1pt, font=\scriptsize] {$B=(0,-w)$};
    \draw[thick, red!75!black] (0, 1.55) -- (0, -1.50);

    \coordinate (T1) at (1.15, 1.013);
    \coordinate (T2) at (-1.32, 1.013);
    \coordinate (B1) at (1.15, -0.844);
    \coordinate (B2) at (-1.32, -0.844);
    \draw[thick, holdsK!55!black] (T2) -- (T1);
    \draw[thick, holdsK!55!black] (B2) -- (B1);
    \draw[thick, orange!80!black] (T1) -- (B1);
    \draw[thick, orange!80!black] (T2) -- (B2);
    \foreach \pt in {T1, T2, B1, B2} \fill[black] (\pt) circle (1.8pt);

    \node[anchor=west, font=\scriptsize, blue!70!black] at (1.35, 1.22) {$-Y_T(X)$};
    \node[anchor=west, font=\scriptsize, blue!70!black] at (1.18, -1.28) {$-w + Y_B(X)$};
    \node[above, font=\scriptsize] at (1.15, 1.57) {$X_1$};
    \node[above, font=\scriptsize] at (-1.32, 1.57) {$X_2$};
    \draw[dotted, black!60] (1.15, 1.55) -- (T1);
    \draw[dotted, black!60] (-1.32, 1.55) -- (T2);
  \end{scope}
\end{tikzpicture}
\caption{\textbf{(a)}~Parallel-chord involutions $f_u$ and $f_v$ for a direction $u$ (dashed: tangents parallel to $u$) and its conjugate affine-diameter direction $v = v(u)$ (red chord $AB$; $\theta_0$ is the angle of the outward normal at $A$, Section~\ref{sec:setup}), drawn on an ellipse where commutativity $F_{u,v}^2 = \id$ holds: every point $P \in \gamma$ lies on an inscribed parallelogram with sides parallel to $u$ and $v$. \textbf{(b)}~In sheared coordinates $(X, y)$ with $u$ horizontal and $v$ vertical, $-Y_T(X)$ is the top arc near $A$ and $-w + Y_B(X)$ is the bottom arc near $B$ ($w$ is the width between the two $u$-tangents). Commutativity near $AB$ says that whenever the top arc has the same height at $X_1$ and $X_2$ ($Y_T(X_1) = Y_T(X_2)$), so does the bottom arc ($Y_B(X_1) = Y_B(X_2)$), yielding the third-order and fifth-order Taylor identities of Lemma~\ref{lem:local-invariants}.}
\label{fig:setup}
\end{figure}

%% file: fig3_radon.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.05, font=\small, >=stealth]
  \fill[black] (0,0) circle (2pt) node[below, yshift=-3pt, font=\scriptsize] {$0$};

  \coordinate (G1) at ({1.95*cos(46.13)+0.08*cos(138.39)}, {1.35*sin(46.13)-0.08*sin(138.39)});
  \coordinate (G1m) at ({-(1.95*cos(46.13)+0.08*cos(138.39))}, {-(1.35*sin(46.13)-0.08*sin(138.39))});
  \coordinate (G2) at ({1.95*cos(133.87)+0.08*cos(401.61)}, {1.35*sin(133.87)-0.08*sin(401.61)});
  \coordinate (G2m) at ({-(1.95*cos(133.87)+0.08*cos(401.61))}, {-(1.35*sin(133.87)-0.08*sin(401.61))});

  \fill[holdsK!20] (0,0) -- (G1) -- ($(G1)+(G2)$) -- (G2) -- cycle;
  \draw[dashed, holdsK!55!black] (G1) -- ($(G1)+(G2)$) -- (G2);

  \draw[very thick, blue!70!black, domain=0:360, samples=160, smooth cycle]
    plot ({1.95*cos(\x) + 0.08*cos(3*\x)}, {1.35*sin(\x) - 0.08*sin(3*\x)});

  \draw[thick, red!75!black] (G1m) -- (G1);
  \draw[thick, orange!85!black] (G2m) -- (G2);

  \draw[thick, orange!85!black, dashed] ($(G1)-0.65*(G2)$) -- ($(G1)+0.65*(G2)$);
  \draw[thick, red!75!black, dashed] ($(G2)-0.65*(G1)$) -- ($(G2)+0.65*(G1)$);

  \draw[->, thick, black] (G1) -- ($(G1) + (0.49, 0.69)$) node[above right, font=\scriptsize] {$e(\theta_1)$};
  \draw[->, thick, black] (G2) -- ($(G2) + (-0.49, 0.69)$) node[above left, font=\scriptsize] {$e(\theta_2)$};

  \fill[black] (G1) circle (2.2pt) node[right, xshift=4pt, yshift=-2pt, font=\scriptsize] {$\tilde{\gamma}(\theta_1)$};
  \fill[black] (G1m) circle (1.8pt) node[below left, font=\scriptsize] {$-\tilde{\gamma}(\theta_1)$};
  \fill[black] (G2) circle (2.2pt) node[left, xshift=-4pt, yshift=-2pt, font=\scriptsize] {$\tilde{\gamma}(\theta_2)$};
  \fill[black] (G2m) circle (1.8pt) node[below right, font=\scriptsize] {$-\tilde{\gamma}(\theta_2)$};

  \node[font=\footnotesize, holdsK!45!black, align=center] at (0, 0.96) {Area $K$\\[-2pt]\scriptsize$=$ const.};
  \node[font=\footnotesize, blue!70!black] at (1.98, -0.58) {$\tilde{\gamma}$};

  \node[anchor=west, draw=black!35, fill=black!3, rounded corners=3pt, inner sep=7pt, align=left, font=\footnotesize] at (3.25, 0.1) {%
    \textbf{Radon duality on $\tilde{\gamma}$:}\\[4pt]
    $\tilde{\gamma}(\theta_1)\cdot e(\theta_2) = 0 \iff \tilde{\gamma}(\theta_2)\cdot e(\theta_1) = 0$\\[4pt]
    $K = \det[\tilde{\gamma}(\theta_1), \tilde{\gamma}(\theta_2)] = \dfrac{\tilde{h}(\theta_1)\tilde{h}(\theta_2)}{\sin(\theta_2-\theta_1)} = \text{const.}$\\[7pt]
    $\dfrac{d\tau_2}{d\tau_1} = \dfrac{f(\theta_1)}{K^2}, \qquad f(\theta_1)\,f(\theta_2) = K^4$\\[7pt]
    $\dfrac{\dot{f}(\theta_2)^2}{f(\theta_2)^3} = \dfrac{\dot{f}(\theta_1)^2}{f(\theta_1)^3} \quad \text{(Prop.\ \ref{prop:H-invariance})}$
  };
\end{tikzpicture}
\caption{The central symmetrization $\tilde{\gamma}(\theta) = \frac{1}{2}(\gamma(\theta) - \gamma(\theta+\pi))$ is a Radon curve (Proposition~\ref{prop:radon}): for any two conjugate diameters (red and orange), each is parallel to the tangents at the ends of the other (matching colors are parallel), the spanned parallelogram has constant area $K$, and the Blaschke function $f = \tilde{R}\tilde{h}^3$ satisfies $f(\theta_1)f(\theta_2) = K^4$ and the invariance $\dot{f}(\theta_2)^2/f(\theta_2)^3 = \dot{f}(\theta_1)^2/f(\theta_1)^3$ (where dots denote $d/d\tau$, with $d\tau = d\theta/w(\theta)^2$ as in Proposition~\ref{prop:radon}(b)) proved in Section~\ref{sec:contradiction} (Proposition~\ref{prop:H-invariance}).}
\label{fig:radon}
\end{figure}

%% file: fig4_energy_gap.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  declare function={
    Vtilde(\z) = 192*(
      \z/(4/3) + (\z^2)/(10/3) + (\z^3)/(16/3) + (\z^4)/(22/3)
      + (\z^5)/(28/3) + (\z^6)/(34/3) + (\z^7)/(40/3) + (\z^8)/(46/3)
      + (\z^9)/(52/3) + (\z^10)/(58/3) + (\z^11)/(64/3) + (\z^12)/(70/3)
      + (\z^13)/(76/3) + (\z^14)/(82/3) + (\z^15)/(88/3) + (\z^16)/(94/3)
    );
    Hone(\x) = 4*(\x/(1-\x))*(Vtilde(0.5) - Vtilde(\x));
    Htwo(\x) = 4*((0.5-\x)/0.5)*(Vtilde(0.5) - Vtilde((0.5-\x)/(1-\x)));
  }
]
\begin{axis}[
  width=11.8cm,
  height=5.4cm,
  xmin=0, xmax=0.26,
  ymin=0, ymax=108,
  xtick={0, 0.05, 0.10, 0.15, 0.20, 0.25},
  xticklabels={$0$, $0.05$, $0.10$, $0.15$, $0.20$, $0.25$},
  ytick={0, 20, 40, 60, 80, 100},
  xlabel={$x = q(\theta_1)^2$ (squared curvature asymmetry near a zero of $q$)},
  ylabel={Radon invariant $H(f) = \dot{f}^2 / f^3$},
  xlabel style={font=\small},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major,
  grid style={black!10},
  legend pos=north west,
  legend style={font=\scriptsize, draw=black!30, fill=white, fill opacity=0.95},
  axis lines=left,
]
  \addplot[name path=H2, domain=0:0.25, samples=80, very thick, ruledNow] {Htwo(x)};
  \addlegendentry{$H\bigl(f(\theta_2)\bigr)$ (near $q^2=\sigma$): slope $4\sigma\tilde{V}'(\sigma) \approx 508.9$}

  \addplot[name path=H1, domain=0:0.25, samples=80, very thick, blue!75!black, densely dashed] {Hone(x)};
  \addlegendentry{$H\bigl(f(\theta_1)\bigr)$ (near $q^2=0$): slope $4\tilde{V}(\sigma) \approx 374.6$}

  \addplot[ruledBefore!55] fill between[of=H1 and H2];

  \addplot[domain=0:0.11, samples=2, thick, ruledNow, dotted] {508.9*x};
  \addplot[domain=0:0.13, samples=2, thick, blue!75!black, dotted] {374.6*x};

  \draw[<->, thick, black] (axis cs:0.125, {Hone(0.125)}) -- (axis cs:0.125, {Htwo(0.125)});
  \node[anchor=north west, align=left, font=\scriptsize, fill=white, inner sep=2.5pt, draw=black!25, rounded corners=1pt]
    (gapbox) at (axis cs:0.115, 31) {Strictly positive gap\\contradicts $H(f(\theta_2)) = H(f(\theta_1))$};
  \draw[->, thin, black!70] (gapbox.north west) -- (axis cs:0.125, 45);
\end{axis}
\end{tikzpicture}
\caption{The global contradiction of Section~\ref{sec:contradiction}, illustrated at a hypothetical nonzero maximum $\sigma = \max q^2 = 0.5$ (no such oval exists). The two curves plot the same quantity $H(f)$ at a direction and at its conjugate direction; by the Radon invariance of $H(f)$ (Proposition~\ref{prop:H-invariance}) they would have to coincide, yet the energy integral (Proposition~\ref{prop:energy}) gives a strictly steeper slope at $x = 0^+$ for $H(f(\theta_2))$ than for $H(f(\theta_1))$ (dotted tangents in each curve's color): $4\sigma\tilde{V}'(\sigma) - 4\tilde{V}(\sigma) = 768\sum_{n=2}^{\infty} \frac{(n-1)\sigma^n}{2n-2/3} > 0$. Hence $\sigma = 0$, forcing $q \equiv 0$ and $\gamma$ to be an ellipse.}
\label{fig:energy-gap}
\end{figure}